\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}

\hypersetup{pdftitle={Prime-power factorial moments and sharp windows for trinomials},pdfauthor={Christopher D. Long}}
\title{Prime-power factorial moments and sharp windows for trinomials}
\author{Christopher D. Long}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Let $L(x^j)=j!$. For twin primes $p,p+2$ and any three exponents below $p$, no nonzero complex polynomial on that support has zero factorial moments at all three orders $p,p+1,p+2$. Two orders can vanish, so the length is sharp. More generally, on $r$ prescribed exponents we impose $r-1$ moment equations at powers of distinct odd primes. If the exponents lie in one interval between successive multiples of each prime, including the left endpoint and excluding the right, the projective solutions form one reduced Galois orbit of degree the product of the orders. Every even moment is nonzero on this orbit. The proof uses divisibility of ramification indices and a complete intersection calculation.
\end{abstract}

\section{Factorial moments on a fixed support}
Let $L:\C[x]\to\C$ be the linear functional $L(x^i)=i!$ and put $I_n(f)=L(f^n)$. The Strong Factorial Conjecture of Edo and van den Essen \cite[Definition~2.7, Conjecture~2.8 and Remark~2.9]{edo} asks whether every block of $r$ consecutive positive orders contains a nonzero moment whenever $f$ has $r$ nonzero terms. We start with a sharp case.

\begin{theorem}\label{twin}
Let $p$ and $p+2$ be twin primes. On any three distinct exponents from $\{0,\ldots,p-1\}$, every nonzero complex polynomial $f$ supported there satisfies
\[
 (I_p(f),I_{p+1}(f),I_{p+2}(f))\ne(0,0,0).
\]
There are trinomials on each such support with the first two moments in this block zero. There are also trinomials with just the middle moment nonzero in the block.
\end{theorem}

The restriction on the support can be relaxed. For a finite nonempty set $S$ of nonnegative integers, say that a prime $p$ satisfies the \emph{block condition} if
\begin{equation}\label{block}
 \lfloor\min(S)/p\rfloor=\lfloor\max(S)/p\rfloor.
\end{equation}
For each $n\ge1$ the homogeneous polynomial
\[
 F_n(X)=L\left(\left(\sum_{i\in S}X_i x^i\right)^n\right)
\]
has rational coefficients. Given a projective point, its field of definition here means the field over $\Q$ generated by its coordinate ratios, using any one nonzero coordinate as denominator.

\begin{theorem}\label{orbit}
Let $|S|=r\ge2$. For $1\le j<r$ let $n_j=p_j^{e_j}$ with $e_j\ge1$ and distinct odd primes $p_j$ satisfying \eqref{block}. Write $D=\prod_{j=1}^{r-1} n_j$. The common zero scheme of $F_{n_1},\ldots,F_{n_{r-1}}$ in $\mathbb P^{r-1}$ over $\C$ consists of $D$ reduced points with every coordinate nonzero. They form one Galois orbit over $\Q$. Each point has field of definition of degree $D$. At every such point the following hold.
\begin{enumerate}
\item Every moment of positive even order is nonzero.
\item For any prime $p$ satisfying \eqref{block}, a zero moment at order $p^e$, $e\ge1$, requires $p^e\mid D$.
\end{enumerate}
\end{theorem}

In particular, for a polynomial with $r$ terms, at most $r-1$ distinct odd primes satisfying \eqref{block} can have any positive power at which the moment vanishes. If one even moment vanishes, at most $r-2$ such primes are possible. For each support the first bound is attained by selecting $r-1$ primes greater than all the exponents.

\paragraph{Related work.}
Barez \cite[Theorem~1.2]{barez} gives a window length depending on dimension and degree. Van Rijn \cite[Theorem~1]{binom} proves the sharp consecutive bound for univariate binomials. His research notes give a fixed-start trinomial result for a sufficiently distant third exponent \cite{far}, valuation criteria for prime-power progressions \cite[Secs.~1, 3--4]{dominance} and a projective degree bound for intersections of consecutive ternary moment forms \cite{bezout}. The distinction we use is that a single zero at a prescribed order forces \emph{divisibility} of the coefficient field degree at that order. The lower bound obtained by combining distinct primes then exhausts the intersection degree. Theorem~\ref{orbit} concerns generally nonconsecutive orders. We do not prove the unrestricted Strong Factorial Conjecture.

\section{A divisibility constraint}
\begin{lemma}\label{ram}
Let $n=p^e k$, $e\ge1$, $k\ge1$, and let $f=\sum_{i\in S}c_i x^i$ have nonzero algebraic coefficients. Suppose $\lfloor ki/p\rfloor$ is the same for every $i\in S$, where $S$ is finite and nonempty. Let $K$ be the number field generated by the coefficient ratios. If $I_n(f)=0$, the ramification index at \emph{every} place of $K$ over $p$ is divisible by $p^e$. In particular $p^e\mid[K:\Q]$.
\end{lemma}
\begin{proof}
Scale one coefficient to one. At a place above $p$ write $v(p)=1$, and set $J=1+p+\cdots+p^{e-1}$. For multiplicities $m_i$ summing to $n$, put $D=\sum i m_i$. The individual summand is
\[
 \frac{n!}{\prod m_i!}\,D!\prod c_i^{m_i}.
\]
In Legendre's formula for $D!$ all levels above $e$ have the same total contribution $U$ for every summand, because $D/p^{e+1}$ is a convex combination of the $ki/p$ lying in one unit interval with integer endpoints (right endpoint omitted).

At level $1\le l\le e$ the multinomial contributes
\[
 \left\lfloor n/p^l\right\rfloor-\sum_i\left\lfloor m_i/p^l\right\rfloor
 =\sum_i\{m_i/p^l\}.
\]
This nonnegative integer is at least one if $p^l\nmid D$, so it compensates for rounding $D/p^l$ down. Dropping nonnegative higher multinomial contributions, the valuation is at least
\[
 U+\sum_i m_i\left(v(c_i)+iJ/p^e\right).
\]
Equality holds for every pure term $m_i=n$. Thus a zero requires a tie between two distinct minimal weights. It implies $v(c_i/c_j)=(j-i)J/p^e$. Since $0<|j-i|<p$ and $p\nmid J$, the reduced denominator is $p^e$. The value group forces the assertion for the ramification index. Summing ramification indices times residue degrees \cite[Tag 0EXQ]{stacks} proves the assertion for $[K:\Q]$.
\end{proof}

The common floor in Lemma~\ref{ram} controls all levels above $e$ in the factorial valuation. A bound on the width alone does not justify that step. For example take $n=p>2$ and exponents $p-1,p$. In the term with one copy of the lower exponent, the multinomial and factorial together have valuation $1+v_p((p^2-1)!)=p$. The weighted average of the pure valuations is
\[
 \frac{p-1+(p-1)(p+1)}{p}=p+1-\frac2p>p .
\]
Thus the estimate by linear interpolation between the two pure valuations would fail here.

\section{The orbit and the window}
\begin{proof}[Proof of Theorem~\ref{orbit}]
We induct on $r$, allowing the base case $r=1$ with no equations, a single rational point and $D=1$. A monomial has no zero moments. Assume $r\ge2$.

First impose the initial $r-2$ equations on any coordinate hyperplane. This removes one exponent, preserving all block conditions. By induction all points there have field degree $\prod_{j=1}^{r-2} n_j$. None can satisfy the last equation, since Lemma~\ref{ram} with $k=1$ would force $n_{r-1}$ to divide this product. Consequently the full intersection misses every coordinate hyperplane.

For clarity, one can compute its length in a single chart. Write $R=\Q[X_i:i\in S]$ and let $A$ be the quotient by the $r-1$ forms. For any coordinate $X_i$, adjoining $X_i$ to the forms gives a homogeneous system of parameters, since the only affine common zero over $\C$ is the origin. This sequence is regular by the Cohen--Macaulay property of polynomial rings \cite[Tag 02JN]{stacks}. One can localize at the homogeneous maximal ideal to apply the local criterion, since a nonzero homogeneous kernel would survive there. Hence $X_i$ is a nonzero divisor in $A$ and the Hilbert series of $A/X_iA$ is
\[
 \prod_{j=1}^{r-1}(1+z+\cdots+z^{n_j-1}).
\]
A homogeneous basis of this quotient lifts to a free basis of $A$ over $\Q[X_i]$. Generation follows by induction on degree. In a relation divide out the largest common power of $X_i$ and reduce modulo $X_i$ to get a contradiction. Evaluating the series at $1$ gives rank $D$. Setting $X_i=1$ therefore gives a rational algebra of dimension $D$ representing the entire intersection.

For any maximal ideal of that algebra the residue field is the field of the coordinate ratios. Each $n_j$ divides the degree of this field by Lemma~\ref{ram}. The orders are pairwise coprime, so the field has degree at least $D$. The quotient map is an isomorphism by dimension. This proves that the algebra is a field of degree $D$. Separability gives the asserted reduced orbit over $\C$.

The field has odd degree and hence a real embedding. At the corresponding real point, for every $m\ge1$,
\[
 I_{2m}(f)=\int_0^\infty f(x)^{2m}e^{-x}\,dx>0 .
\]
Since the moment forms are rational, nonvanishing holds throughout the orbit. The remaining divisibility assertion follows by applying Lemma~\ref{ram} once more.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{twin}]
Apply Theorem~\ref{orbit} to the two endpoints. Their common zeros are exact trinomials with nonzero middle moment. For sharpness at the first two orders, the two positive-degree forms $F_p,F_{p+1}$ in three variables have a common projective zero by the height theorem. No such point lies on a coordinate line, by Theorem~\ref{orbit} on two exponents with order $p$ and even moment $p+1$. This proves both assertions.
\end{proof}

The same proof works for the three orders $P,M,Q$ whenever $P,Q$ are positive powers of distinct odd primes satisfying \eqref{block} and $M$ is positive and even. For example $11,12,13$ work on every triple in $[143j,143j+10]$ and $25,26,27$ on every triple in $[15j,15j+2]$, for all integers $j\ge0$. The assertion for trinomials uses no assumption about the infinitude of twin primes.

\section*{Acknowledgments and disclosure}
Christopher D. Long directed the research. OpenAI ChatGPT and Codex assisted with mathematical arguments, literature searches, drafting, adversarial review and computational checks. The text is primarily AI-generated. Human understanding covers the statements and results. The proofs have not been independently verified by a human or formalized.
Correspondence to \href{mailto:galizur@gmail.com}{\texttt{galizur@gmail.com}}.

\begingroup\small\raggedright

\endgroup
\end{document}